\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{accent}{HTML}{096861}
\hypersetup{colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={A four-edge counterexample to Gao's degree-balance conjecture},pdfauthor={Daniel Cahill}}
\newtheorem{theorem}{Theorem}
\title{A four-edge counterexample to Gao's degree-balance conjecture}
\author{Daniel Cahill\\Independent researcher\\
\href{https://orcid.org/0009-0009-0829-9389}{ORCID: 0009-0009-0829-9389} \quad
\href{https://daniel-cahill.drakokorian.chatgpt.site/}{Research portfolio}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Gao asked whether the maximizer of the Randi\'c index plus its
reciprocal, among uniform hypergraphs with a prescribed number of
edges, has nearly equal vertex degrees when the edge count lies strictly
between consecutive complete-hypergraph edge counts. We disprove
Conjecture~5.1(2) by showing that the paw graph is a global maximizer
among all finite simple graphs with four edges, including disconnected
competitors. Its degree spread is two, while the conjecture requires
at most one.
\end{abstract}

\section{Statement}
For a finite simple $k$-uniform hypergraph $H$, let
$d_v$ be its vertex degrees and write
\[
 S(H)=R(H)+RR(H)=\sum_{e\in E(H)}f\left(\prod_{v\in e}d_v\right),
 \qquad f(t)=\sqrt{t}+\frac1{\sqrt{t}}.
\]
Gao~\cite[Conjecture 5.1(2), p.~14]{gao} conjectures that if a
connected $k$-uniform hypergraph maximizes $S$ among all $k$-uniform
hypergraphs with $m\ge3$ edges, and
$\binom{n}{k}<m<\binom{n+1}{k}$, then the maximizer has precisely
$n+1$ vertices and its maximum and minimum degrees differ by at most
one. We use $k=2$, so competitors are ordinary simple graphs; possible
isolated vertices in those competitors do not affect the objective.

\begin{theorem}\label{result}
Among all finite simple graphs with four edges, the paw graph
(a triangle with one pendant edge) attains the maximum of $S$.
Its four degrees are $3,2,2,1$. Consequently Gao's
Conjecture~5.1(2) is false.
\end{theorem}

\section{Proof of global optimality}
For $1\le s<t$, the identity
\[
 f(t)-f(s)=(\sqrt{t}-\sqrt{s})
 \left(1-\frac1{\sqrt{st}}\right)>0
\]
shows that $f$ is strictly increasing on $[1,\infty)$.
The four edge products of the paw are $6,6,4,3$, giving
\begin{equation}\label{paw}
 S(P)=2f(6)+f(4)+f(3).
\end{equation}

Let $G$ be any finite simple graph with exactly four edges.
Every vertex has degree at most four. If all degrees are
at most two, every edge product is at most four and
$S(G)\le4f(4)=10$. If some vertex has degree four, every
edge is incident to this vertex, so the support is a four-edge
star and the graph again has $S(G)=4f(4)$.

In the remaining case choose a degree-three vertex $u$.
Among the four edges, exactly one, say $e$, is not incident
to $u$. Each vertex other than $u$ has degree at most two,
since at most one edge can join it to $u$ and at most one
other edge is available. The three neighbors of $u$ are
distinct and only two vertices can be endpoints of $e$;
thus at least one of the neighbors has degree one.
It follows that the three incident-edge products are at
most $3,6,6$ after a suitable ordering, and the remaining
edge product at most four. By monotonicity,
$S(G)\le f(3)+2f(6)+f(4)=S(P)$.

Finally, $S(P)>10$. An exact rational check uses
$\sqrt6<5/2$ and $\sqrt3<7/4$:
\[
 S(P)=\frac{14}{\sqrt6}+\frac52+\frac4{\sqrt3}
 >\frac{28}5+\frac52+\frac{16}7=\frac{727}{70}>10.
\]
All cases are exhausted, including arbitrary disconnected
graphs, and the paw attains the bound. The graph is connected,
with $m=4$, $\binom32=3<4<6=\binom42$, and degree spread $3-1=2$.
This proves Theorem~\ref{result}.

The counterexample concerns clause (2) only. No classification
of all maximizers is needed for the disproof.

\section*{Proof verification}
The accompanying Lean~4 project formalizes the score on all finite
simple graphs, with unordered edges counted exactly once.
\texttt{Gao.paw\_global} proves the maximum over every four-edge
graph, with arbitrary finite vertex set and isolated vertices permitted.
The exact literal paw is connected, has four edges and degrees
$(3,2,2,1)$. The theorem \texttt{Gao.original\_counterexample}
negates the second clause specialized to $k=2$.

For the full original quantifiers, the project also models a simple
uniform hypergraph as a set of distinct $k$-vertex subsets, with
connectivity given by the two-section graph. The exact bijection between
2-uniform hypergraphs and simple graphs preserves the edge count,
every vertex degree, adjacency, connectivity and the score.
\texttt{Gao.original\_uniform\_counterexample} consequently negates
the universal second clause for all $k\ge2$. This refutes the original
conjunction; it does not prove or disprove clause (1) separately.

The source-only clean build passed at trust zero with Lean 4.19.0
and pinned Mathlib revision
\begin{center}
\small\texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}.
\end{center}
All 48 listed axiom audits use only the standard axioms of Lean.
An optional independent finite diagnostic considers all labeled
four-edge graphs on eight vertices and uses rational enclosures of
square roots to compare every degree-product profile. It is not
used in the kernel proof.

\section*{AI-use disclosure}
This research was directed by Daniel Cahill. AI assistance was used
in developing and checking the proof, preparing the manuscript and
implementing the accompanying formalization.


\begin{thebibliography}{9}
\bibitem{gao}
W. Gao, On the sum of the Randi\'c index and the reciprocal Randi\'c
index of uniform hypergraphs,
\emph{Discrete Mathematics Letters} \textbf{17} (2026), 7--14,
\href{https://doi.org/10.47443/dml.2025.164}{doi:10.47443/dml.2025.164}.
\end{thebibliography}
\end{document}